\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{needspace}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={The critical point of the McCoy-Wu random Ising model},pdfauthor={Yan Ru Pei},pdfkeywords={Ising model, layered disorder, McCoy-Wu model, critical temperature, Edwards-Anderson model, random matrix products}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\newcommand{\cT}{\mathcal T}
\newcommand{\cK}{\mathcal K}
\newcommand{\GU}{\Gamma_{\!U}}
\newcommand{\GV}{\Gamma_{\!V}}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\arcsinh}{arcsinh}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\tikzset{every picture/.append style={line width=0.6pt}}
\title{\bfseries The critical point of the\\ McCoy--Wu random Ising model}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 22, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25537095}}
\begin{document}
\maketitle
\begin{abstract}
In the two-dimensional Ising model of McCoy and Wu the couplings are random from layer to layer and constant along each layer. They argued in 1968 that its transition sits where the couplings along the layers and the dual couplings between them balance on average. We prove this for independent and identically distributed ferromagnetic layers. Let \(b\) be the coupling along a layer and \(a\) the Kramers--Wannier dual of the coupling to the next layer, with the inverse temperature included. If \(\E b<\E a\), the infinite-volume Gibbs state is almost surely unique. If \(\E a<\E b\), there is almost surely a spontaneous magnetization in every layer. Under mild moment conditions this gives a single critical temperature. Both halves rest on one estimate, a decay bound across the layers which is uniform in the displacement along them. Applied to the dual model it rules out large dual circuits. Applied to the model itself, together with a lower bound on the spectral gap of the row transfer matrix of a strip, it rules out magnetization. The estimate allows couplings of both signs. If the couplings along the layers have a symmetric law and all couplings are integrable, it gives decay of the disorder average of the squared two-point function at every positive temperature, in infinite strips and uniformly in their width.
\end{abstract}

\section{Introduction}

\subsection{The model and its transition point}

On the square lattice with coupling \(b\) in one direction and \(\kappa\) in the other, the Ising model is critical when \(b\) equals the dual of \(\kappa\) \cite{KW}. McCoy and Wu \cite{MW1} asked what happens when the couplings are random but depend on one coordinate only. Their model stays accessible to exact methods, because translation invariance along the layers reduces it to products of random \(2\times2\) matrices. It has served since then as the basic example of a phase transition with disorder that is perfectly correlated in one direction, and it is the classical counterpart of the random transverse-field Ising chain \cite{Fisher}.

We take the layers to be the columns of \(\Z^2\). The spins \(\sigma_{x,y}=\pm1\) interact with strength \(b_x\ge0\) along column \(x\), that is, on every bond \(\{(x,y),(x,y+1)\}\), and with strength \(\kappa_x\ge0\) on every bond \(\{(x,y),(x+1,y)\}\). The Gibbs weight is the exponential of the sum of coupling times \(\sigma\sigma'\) over the bonds, so the inverse temperature is included in \(b\) and \(\kappa\). Put
\begin{equation}\label{eq:dual}
 a_x=\kappa_x^*,\qquad u^*=-\tfrac12\log\tanh u ,
\end{equation}
with \(a_x=\infty\) when \(\kappa_x=0\). The map \(u\mapsto u^*\) is a decreasing involution of \((0,\infty)\). Let \(\ang{\cdot}^+\) be the plus state and \(m_x=\ang{\sigma_{x,0}}^+\) the magnetization of column \(x\), which does not depend on the row.

\Needspace{9\baselineskip}
\begin{theorem}\label{th:main}
Let \((b_x,\kappa_x)_{x\in\Z}\) be independent and identically distributed pairs with \(b_x,\kappa_x\ge0\).
\begin{enumerate}
\item[(A)] If \(\E b_0<\E a_0\le\infty\), then almost surely \(m_x=0\) for every \(x\), and there is only one Gibbs state.
\item[(B)] If \(\E a_0<\E b_0\le\infty\), then almost surely \(m_x>0\) for every \(x\).
\end{enumerate}
\end{theorem}

The case \(\E a_0=\E b_0\) is not covered, see Section~\ref{sec:open}. The two couplings of a pair may depend on each other. In the homogeneous case the theorem recovers the condition \(\sinh2b\,\sinh2\kappa=1\) for the critical point. If \(b\) is constant and only \(\kappa\) is random, the condition reads \(b=\E\kappa^*\).

\begin{corollary}\label{co:beta}
Let \(b_x=\beta J_x\) and \(\kappa_x=\beta K_x\) with \((J_x,K_x)\) independent and identically distributed, \(J_x\ge0\) not almost surely zero, \(\E J_x<\infty\), \(K_x>0\) almost surely and \(\E\log^+(1/K_x)<\infty\). There is exactly one \(\beta_c\in(0,\infty)\) with \(\E\,\beta_cJ_0=\E(\beta_cK_0)^*\). For \(\beta<\beta_c\) the Gibbs state is almost surely unique. For \(\beta>\beta_c\) there is almost surely a spontaneous magnetization in every column.
\end{corollary}
\begin{proof}
The left side is linear and increasing in \(\beta\), starting at zero. Since \(u^*\le\frac12\log(1/u)+C\) for \(u\le1\) and \(u^*\le Ce^{-2u}\) for \(u\ge1\), the right side is finite. By dominated and monotone convergence it is continuous and strictly decreasing, with limit \(\infty\) at \(\beta=0\) and \(0\) at \(\beta=\infty\). So the two sides agree at one point, and Theorem~\ref{th:main} applies on either side of it.
\end{proof}

\subsection{Decay with couplings of either sign}

The estimate behind both halves of Theorem~\ref{th:main} does not need ferromagnetic couplings along the layers. For a finite interval \(I\subset\Z\) let \(\ang{\cdot}_I\) be the Ising model on the strip \(I\times\Z\), free at its two vertical sides. The strip is a one-dimensional system of finite range, so this state is unique. We now allow real couplings and put \(a_x=|\kappa_x|^*\).

\begin{theorem}\label{th:decay}
Let \((b_x,\kappa_x)_{x\in\Z}\) be independent and identically distributed pairs of real numbers with \(\kappa_x\ne0\) almost surely, \(\E(|b_0|+|\kappa_0|)<\infty\) and \(|\E b_0|<\E a_0\le\infty\).
\begin{enumerate}
\item[(i)] There are random variables \(\Xi_{i,j}\), \(i\le j\), whose laws depend only on \(j-i\), such that
\[
 |\ang{\sigma_{i,y}\sigma_{j,y'}}_I|\le\sinh\Xi_{i,j}\qquad\text{for all }y,y'\text{ and all finite intervals }I\ni i,j,
\]
and such that for every \(0<m<2(\E a_0-|\E b_0|)\) there is a finite random constant \(C\) with
\begin{equation}\label{eq:two}
 \Xi_{i,j}\le Ce^{-m(j-i)}\qquad\text{for all }i\le0\le j .
\end{equation}
\item[(ii)] For fixed \(i\le j\), almost surely \(\sup_{I\ni i,j}|\ang{\sigma_{i,0}\sigma_{j,r}}_I|\to0\) as \(|r|\to\infty\).
\item[(iii)] \(\E\,\sup_I\ang{\sigma_u\sigma_v}_I^2\to0\) as \(|u-v|\to\infty\), \(u,v\in\Z^2\), where the supremum is over the finite intervals \(I\) that contain both columns.
\end{enumerate}
\end{theorem}

When \(b_0\) is symmetric its mean is zero, and the condition holds at every temperature. This is the layered version of the Edwards--Anderson spin glass \cite{EA}.

\begin{corollary}\label{co:ea}
Let \(b_x=\beta J_x\) and \(\kappa_x=\beta K_x\) with \((J_x,K_x)\) independent and identically distributed, \(J_x\) symmetric, \(K_x\ne0\) almost surely and \(\E(|J_x|+|K_x|)<\infty\). Then for every \(0<\beta<\infty\)
\[
 \E\ang{\sigma_u\sigma_v}^2\longrightarrow0\qquad\text{as }|u-v|\to\infty,
\]
uniformly over the strips \(I\times\Z\), and hence for every limit of these states as \(I\uparrow\Z\).
\end{corollary}

Gaussian couplings and fair signs \(\pm J,\pm K\) are included. Changing the sign of all spins in some of the columns makes every \(\kappa_x\) positive without changing the \(b_x\). The frustration therefore comes from the signs of the \(b_x\).

\subsection{Earlier work}\label{sec:earlier}

McCoy and Wu \cite{MW1} located the transition by equating the two Lyapunov exponents at zero momentum, for a fixed coupling along the layers and then for any joint law of the two couplings \cite[(2.29) and (2.31)]{MW1}. For one narrow law of the couplings between the layers they found that the part of the specific heat that survives as the width of the law tends to zero is infinitely differentiable but not analytic at this temperature. McCoy \cite{Mc4} found the same singularity for every law of these couplings that is not concentrated at a point.

McCoy \cite{Mc3} computed the average boundary magnetization of a random half-plane for the same narrow law, close to the transition and to leading order in the width of the law. It vanishes linearly as the critical temperature is approached from below and is zero above it. He also proved, by the Griffiths inequalities, that the average boundary magnetization of the half-plane is a lower bound for the magnetization of the plane \cite[Appendix]{Mc3}. So his calculation already gives order in the plane on one side of the transition, and part (B) of Theorem~\ref{th:main} is close to what was known. Our proof of it does not use this calculation, and it covers every law of the pair \((b_0,\kappa_0)\).

On the other side the inequality gives no information. McCoy states that he could not show directly that the magnetizations of the plane and of the boundary vanish at the same temperature, and he assumes it \cite[Section~1]{Mc3}. In \cite[Section~6]{MW2} the vanishing of the magnetization above the critical temperature is likewise an expectation. Part (A) of Theorem~\ref{th:main} proves it for independent and identically distributed layers. At the critical temperature itself, which McCoy's assumption includes, the question stays open.

In the random transverse-field Ising chain the critical point is where the averages of the logarithms of the fields and of the couplings agree, a condition usually credited to Pfeuty \cite{Pf}. There the magnetization of the end spin has an explicit formula, and its average is positive on one side of this point and zero on the other \cite[\S4.1.2]{IM}. By the same comparison this gives order inside the chain on the first side.

McCoy and Wu already remarked that the critical temperature may be zero when the coupling along the layers is random with a symmetric law \cite[Section~5]{MW1}. For layered couplings of arbitrary sign a criticality condition in terms of averages was derived by Wolff, Hoever and Zittartz \cite{WHZ}, see also \cite{HWZ}, and by Kardar and Berker \cite{KB}, who obtain quenched disorder as the limit of long periods. Shankar and Murthy \cite{SM1,SM2} treated random signs by a map to one-dimensional chains in a random field. They find an infinite correlation length only where the average coupling along the layers equals the dual coupling, and Griffiths singularities of the free energy at two further points. For symmetric layers one therefore expects a finite correlation length at every positive temperature. Corollary~\ref{co:ea} proves one consequence, the decay of correlations in limits of free strips.

On the mathematical side, Giacomin and Greenblatt \cite[\S1.5]{GG} describe the location of the transition as an open problem. The free energy of the model is, up to an explicit additive term, an integral, over the momentum along the layers, of Lyapunov exponents of products of random \(2\times2\) matrices, and the claim of McCoy and Wu is that the transition occurs exactly when the two exponents at zero momentum coincide. At zero momentum the matrices of Section~\ref{sec:strip} are diagonal and the exponents are \(\pm2(\E a_0-\E b_0)\), so they coincide exactly when \(\E a_0=\E b_0\). Theorem~\ref{th:main} proves this claim for independent and identically distributed layers when the transition is understood as the change from a unique Gibbs state to spontaneous magnetization. The question in \cite{GG} concerns the analyticity of the free energy in the temperature, and that part remains open. The singular behaviour of the Lyapunov exponent at small momentum, which bears on it, is analysed in \cite{CGG,GG}. A paper of Q.~Moulard on the infinite-order transition of the McCoy--Wu model is announced in \cite{MT} as in preparation. We have not seen it and do not know how far it overlaps with the results proved here.

For periodic layers the critical point follows from the theorem of Cimasoni and Duminil-Copin \cite{CDC} on doubly periodic planar graphs. Au-Yang and McCoy \cite{AM} found that the specific heat then diverges logarithmically, with an amplitude that vanishes as the period grows if the couplings between the layers in one period are independent with a common law that is not concentrated at a point. Chelkak, Hongler and Mahfouf \cite{CHM} express the magnetization of a layered model in the half-plane, for arbitrary layers, through orthogonal polynomials. They ask which layers have vanishing magnetization, with random layers as a motivation. Mahfouf \cite[\S5.1]{Mah} derives crossing estimates in a box of side \(n\) for a layered model whose layers deviate from criticality by independent random signs times \(n^{-\alpha}\) with \(\frac12<\alpha<1\), so that the disorder vanishes as the box grows.

For percolation, Ising and Potts models on \(\Z^{d+1}\) with disorder that is constant along one direction, Campanino and Klein \cite{CK} proved almost sure exponential decay across the disordered directions when the couplings are small. Multiscale methods also give decay for the ground state of the Ising model in a random transverse field that is strong compared with the coupling \cite{CKP,Klein}. See \cite[\S1.1.3]{Mavi} for a summary, which also covers laws of the field for which the ground state is ordered at every positive coupling. We work directly with the solvable structure instead and make no smallness assumption.

\subsection{How the proof works}

Translation invariance along the columns lets us use the momentum \(p\) in that direction. By the free-fermion solution \cite{SML} the two-point function of two spins in a strip is a Pfaffian of two-point functions of fermions. For spins in columns \(i\le j\), a Wick expansion bounds it by the hyperbolic sine of a sum of moduli of fermion two-point functions between the columns up to \(i\) and those from \(j\) on (Lemma~\ref{le:wick}). The variable \(\Xi_{i,j}\) is a bound for this sum that does not depend on the strip. The fermion two-point functions in turn are Fourier integrals over \(p\) of entries of the inverse of a tridiagonal matrix, which has two rows for each column of the strip (Lemma~\ref{le:fourier}). The entries of the inverse are expressed through products of \(2\times2\) matrices, one factor for each column and one for each gap. The entry between columns \(i\) and \(j\) has the modulus
\[
 \frac{|\ell_i|\,|r_j|}{2\ang{\ell_i,W_{ij}r_j}},
\]
where \(\ell_i\) and \(r_j\) are vectors collected from the two ends of the strip and \(W_{ij}\) is the product over the columns between \(i\) and \(j\) (Lemma~\ref{le:green}). Everything depends on how small the denominator can be, for the worst momentum.

Two observations settle this. First, the first diagonal entry of any such product is a polynomial in \(\cos p\) all of whose zeros are real and lie outside \([-1,1]\). It is therefore log-concave on \([-1,1]\), and its size at every \(p\) is controlled by its values at \(p=0\) and \(p=\pi\), where the matrices are diagonal (Lemma~\ref{le:zeros}). Second, there is a basis, depending on \(p\), in which all factors have nonnegative entries. In that basis the directions of \(\ell_i\) and \(r_j\) are bounded below, component by component, by a multiple of the first standard basis vector \(e_1\). The multiple depends neither on the momentum nor on the strip, and it deteriorates only subexponentially along the disorder (Lemma~\ref{le:dir}). Rare regions, which are responsible for the Griffiths effects in this model, enter through this factor. Together the two facts bound the denominator from below by \(|\ell_i||r_j|\ang{e_1,W_{ij}e_1}\), up to the subexponential factor, and \(\ang{e_1,W_{ij}e_1}\) grows at least like \(e^{2(\E a_0-|\E b_0|)(j-i)}\). This gives Theorem~\ref{th:decay}(i). For part (ii) we show that the integrands of the Fourier integrals are Lipschitz in \(p\) away from \(0\) and \(\pi\), uniformly in the strip, so that the integrals tend to zero with the distance along the columns. Part (iii) combines the two.

Theorem~\ref{th:decay} assumes integrable couplings and Theorem~\ref{th:main} does not. Each half of the proof of Theorem~\ref{th:main} therefore starts with a reduction. It changes the couplings in the harmless direction and removes or merges some of the columns, which leaves a layered model with better couplings on the same side of the transition.

For the ordered side we then apply \eqref{eq:two} to the dual model, which is again layered, with the roles of \(b\) and \(a\) exchanged. If a long segment of the row \(y=0\) were not connected to infinity in the random-cluster representation, a dual circuit would cross that row on both sides of the segment (Figure~\ref{fig}). Here it matters that \eqref{eq:two} holds with one constant for all \(i\le0\le j\) and is uniform in the two heights.

For the disordered side the Griffiths--Hurst--Sherman inequality bounds the magnetization by a sum of two-point functions from the origin to the sites on the two sides of a strip, one term for each height. The bound \eqref{eq:two} makes each of them exponentially small in the width. Along the strip they decay at a rate given by the spectral gap of its row transfer matrix, so the number of heights that contribute is at most of the order of the width times the inverse gap (Lemma~\ref{le:gap}). A sum rule for the energies of the fermions bounds the inverse gap through the relative second-order coefficient of a matrix product at \(p=0\), and this coefficient grows at most subexponentially in the width (Lemma~\ref{le:sub}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92,font=\footnotesize]
\begin{scope}
\foreach \x in {0,1.5,3} \draw[ink] (\x,-0.4)--(\x,3.4);
\foreach \y in {0,1.5,3} \draw[ink] (-0.4,\y)--(3.4,\y);
\foreach \x in {0.75,2.25} \draw[dualc,dashed] (\x,-0.4)--(\x,3.4);
\foreach \y in {0.75,2.25} \draw[dualc,dashed] (-0.4,\y)--(3.4,\y);
\foreach \x in {0,1.5,3} \foreach \y in {0,1.5,3} \fill[ink] (\x,\y) circle (1.8pt);
\foreach \x in {0.75,2.25} \foreach \y in {0.75,2.25} \draw[dualc,fill=white] (\x,\y) circle (1.8pt);
\node[ink,fill=white,inner sep=1pt] at (1.5,1.12) {\(b_x\)};
\node[ink,fill=white,inner sep=1pt] at (1.95,1.5) {\(\kappa_x\)};
\node[dualc,fill=white,inner sep=1pt] at (2.25,1.88) {\(a_x\)};
\node[dualc,fill=white,inner sep=1pt] at (1.17,2.25) {\(b_x^*\)};
\node[ink] at (1.5,-0.62) {\(x\)};
\node at (1.5,-1.12) {(a)};
\end{scope}
\begin{scope}[xshift=5.9cm]
\draw[gray] (-0.9,-0.4) rectangle (8.9,3.4);
\draw[gray!70] (-0.9,1.5)--(8.9,1.5);
\draw[ink,line width=2pt] (2.9,1.5)--(5.1,1.5);
\foreach \x in {2.9,3.45,4.0,4.55,5.1} \fill[ink] (\x,1.5) circle (2pt);
\draw[dualc,line width=0.9pt] (1.5,1.75)--(1.5,1.25)--(2.05,1.25)--(2.05,0.55)--(3.15,0.55)--(3.15,0.1)--(5.35,0.1)--(5.35,0.75)--(6.45,0.75)--(6.45,2.25)--(5.9,2.25)--(5.9,2.8)--(3.7,2.8)--(3.7,2.35)--(2.05,2.35)--(2.05,1.75)--cycle;
\draw[dualc,fill=white] (1.5,1.75) circle (2pt);
\draw[dualc,fill=white] (6.45,1.75) circle (2pt);
\node[ink] at (4.0,1.18) {\(S_R\)};
\node[dualc,anchor=east] at (1.42,1.88) {\((-l-\frac12,\frac12)\)};
\node[dualc,anchor=west] at (6.52,1.88) {\((k+\frac12,\frac12)\)};
\node[gray] at (-0.5,3.1) {\(+\)};\node[gray] at (8.5,3.1) {\(+\)};
\node[gray] at (-0.5,-0.1) {\(+\)};\node[gray] at (8.5,-0.1) {\(+\)};
\node at (4,-1.12) {(b)};
\end{scope}
\end{tikzpicture}
\caption{(a) The layered model (solid) and its dual (dashed). The dual is layered as well. Its coupling along the column at \(x+\frac12\) is \(a_x=\kappa_x^*\), and its coupling between the columns at \(x\mp\frac12\) is \(b_x^*\). (b) A large box with plus spins outside and the segment \(S_R=\{(x,0):|x|\le R\}\) of the row \(y=0\). If \(S_R\) is not connected to the outside in the random-cluster representation, an open dual circuit surrounds it and crosses the row on both sides, at some \(k,l\ge R\). The two marked dual sites are then connected. The probability of this is at most their two-point function in the dual model, which \eqref{eq:two} makes small when \(\E a_0<\E b_0\), whatever the shape of the circuit.}
\label{fig}
\end{figure}

\section{The strip and its fermions}\label{sec:strip}

In Sections~\ref{sec:strip} and \ref{sec:across} the couplings \(b_x\) are real. The change of sign described after Corollary~\ref{co:ea} preserves the hypotheses of Theorem~\ref{th:decay} and the absolute values of all two-point functions, so we assume \(\kappa_x>0\).

\subsection{Products of two-by-two matrices}

For \(p\in[0,\pi]\) let
\[
 N_p=\begin{pmatrix}-\cos p&\sin p\\ \sin p&\cos p\end{pmatrix},\qquad E_b=e^{2bN_p}=\cosh2b+N_p\sinh2b,\qquad D_a=\begin{pmatrix}e^{2a}&0\\0&e^{-2a}\end{pmatrix},
\]
and \(e_1=(1,0)^T\). These are real symmetric matrices of determinant one. For a finite product \(W\) of factors \(E_b\) and \(D_a\) with \(a>0\), let \(A(W)\) and \(B(W)\) be the sums of its parameters \(a\) and \(b\).

\begin{lemma}\label{le:zeros}
There is a real polynomial \(G\), with only real zeros and none in \([-1,1]\), such that \(\ang{e_1,We_1}=G(\cos p)\). Moreover
\[
 \ang{e_1,We_1}\ge e^{2(A(W)-B(W)\cos p)}\ge e^{2(A(W)-|B(W)|)} .
\]
\end{lemma}
\begin{proof}
The diagonal entries of \(E_b\) are polynomials in \(\cos p\), and its off-diagonal entries are multiples of \(\sin p\). A diagonal entry of \(W\) contains an even number of the latter in each term, so it is a polynomial \(G\) in \(\cos p\).

Let \(c\in\C\) lie outside \((-\infty,-1]\cup[1,\infty)\). Then \((1-c)/(1+c)\) is not in \((-\infty,0]\), and we can choose \(t\) with \(t^2=(1-c)/(1+c)\) and \(\operatorname{Re}t>0\). With \(s=2t/(1+t^2)\) we have \(s^2=1-c^2\), and \(G(c)\) is computed from the matrix \(N=\bigl(\begin{smallmatrix}-c&s\\s&c\end{smallmatrix}\bigr)\) in place of \(N_p\). In the coordinate \(w=v_1/v_2\) on directions, \(N\) has the eigendirections \(w=t\) and \(w=-1/t\), with eigenvalues \(1\) and \(-1\). There is a closed disc \(\Delta\) with \(t\) and \(-1/t\) on its boundary and \(0\) in its interior. If \(t\) is real, take the segment between them as diameter. Otherwise \(t^2\) is not real, \(0\) is not on the line through the two points, and a large disc on the side of \(0\) will do.

The matrix \(e^{2bN}\) multiplies the coordinate \((w-t)/(w+1/t)\) by a positive number. In this coordinate \(\Delta\) is a closed half-plane bounded by a line through the origin, so \(e^{2bN}\) maps the complement of \(\Delta\) in the Riemann sphere to itself. The matrix \(D_a\) acts as \(w\mapsto e^{4a}w\). It also maps this complement into itself, because \(\Delta\) is convex and contains \(0\). The direction of \(e_1\) is \(w=\infty\), outside \(\Delta\). Hence the direction of \(We_1\) is outside \(\Delta\), its first component does not vanish, and \(G(c)\ne0\).

At \(c=\pm1\) the matrices are diagonal and \(G(\pm1)=e^{2(A(W)\mp B(W))}>0\). So all zeros of \(G\) are real and outside \([-1,1]\), \(G\) is positive on \([-1,1]\), and \(\log G\) is concave there. Interpolating between the endpoints gives the bound.
\end{proof}

For \(p\in(0,\pi)\) put \(s=\sin(p/2)\) and \(c=\cos(p/2)\). The vectors \(f_1=(s,c)\) and \(f_2=(c,-s)\) form an orthonormal basis of eigenvectors of \(N_p\) with eigenvalues \(1\) and \(-1\). In this basis
\begin{equation}\label{eq:basis}
\begin{gathered}
 e_1=(s,c),\qquad E_b=\begin{pmatrix}e^{2b}&0\\0&e^{-2b}\end{pmatrix},\qquad D_a=\begin{pmatrix}\alpha&\gamma\\\gamma&\delta\end{pmatrix},\\
 \alpha=c^2e^{-2a}+s^2e^{2a},\quad\delta=c^2e^{2a}+s^2e^{-2a},\quad\gamma=2sc\sinh2a,\quad\alpha\delta-\gamma^2=1 .
\end{gathered}
\end{equation}
All entries are nonnegative. The products of Section~\ref{sec:across} can thus be read as transfer matrices of a one-dimensional Ising chain in a random field, to which column \(x\) contributes \(2b_x\) and each gap a term that depends on \(p\), compare \cite{SM1,SM2}. Inequalities \(v\ge v'\) between vectors will refer to components in the basis \(f\).

\subsection{From spins to fermions}

Fix \(I=\{1,\dots,n\}\). On \((\C^2)^{\otimes n}\) let \(X_x\) and \(Z_x\) be the Pauli matrices at site \(x\), let \(P=\prod_xX_x\), and define
\[
 \xi_x=\Bigl(\prod_{j<x}X_j\Bigr)Z_x,\qquad \eta_x=i\Bigl(\prod_{j<x}X_j\Bigr)X_xZ_x .
\]
These \(2n\) Majorana operators are self-adjoint, square to one and anticommute, and \(X_x=i\xi_x\eta_x\), \(Z_xZ_{x+1}=i\eta_x\xi_{x+1}\). The row transfer matrix is
\[
 \cT=V^{1/2}UV^{1/2},\qquad V=\exp\Bigl(\sum_{x<n}\kappa_xZ_xZ_{x+1}\Bigr),\qquad U=\prod_x(e^{b_x}+e^{-b_x}X_x).
\]
It is real symmetric with strictly positive entries. Assume for now that every \(b_x\) is nonzero, so that \(\cT\) is invertible. For even \(M\) the matrix \(\cT^M\) is positive definite and \(\omega_M(O)=\Tr(\cT^MO)/\Tr\cT^M\) is a state. For Majorana operators \(\psi,\psi'\) and \(0\le r<M\) put
\[
 c^M_{\psi\psi'}(r)=\frac{\Tr(\cT^{M-r}\psi\,\cT^r\psi')}{\Tr\cT^M}.
\]

\begin{lemma}\label{le:wick}
Let \(1\le i\le j\le n\) and \(r\ge0\), and let \(S=\{\xi_l,\eta_l:l<i\}\cup\{\xi_i\}\) and \(T=\{\eta_j\}\cup\{\xi_l,\eta_l:l>j\}\). Then
\[
 |\ang{\sigma_{i,0}\sigma_{j,r}}_I|\le\liminf_{M\to\infty,\ M\ \mathrm{even}}\ \sinh\Bigl(\sum_{\psi\in S}\sum_{\psi'\in T}|c^M_{\psi\psi'}(r)|\Bigr).
\]
\end{lemma}
\begin{proof}
By the Perron--Frobenius theorem the largest eigenvalue \(\lambda\) of \(\cT\) is simple, exceeds the modulus of all others and has a positive unit eigenvector \(\Phi\). The operator \(P\) permutes the basis of spin configurations and commutes with \(\cT\), so \(P\Phi=\Phi\). With \(O=Z_i\) and \(O'=PZ_j\),
\[
 \ang{\sigma_{i,0}\sigma_{j,r}}_I=\lambda^{-r}\ang{\Phi,Z_i\cT^rZ_j\Phi}=\pm\lambda^{-r}\ang{\Phi,O\cT^rO'\Phi}=\pm\lim_{M\to\infty}\frac{\Tr(\cT^{M-r}O\,\cT^rO')}{\Tr\cT^M},
\]
because \(Z_j\Phi=Z_jP\Phi=-PZ_j\Phi\). Up to a unimodular constant \(O\) is the product of the elements of \(S\), and \(O'=\bigl(\prod_{l\ge j}X_l\bigr)\xi_j\) is the product of the elements of \(T\). Both sets have an odd number of elements.

For \(b\ne0\) the operator \(e^b+e^{-b}X\) is a multiple of \(e^{\theta X}\) for some complex \(\theta\). So \(\cT\) is a multiple of a product of exponentials of quadratic forms in the Majorana operators, and conjugation by \(\cT\) acts linearly on their span. Moving one Majorana operator around the trace gives Wick's theorem, since the sum of the identity and the \(M\)-th power of this linear map is invertible (see the proof of Lemma~\ref{le:fourier}). The trace of a product, with the elements of \(S\) inserted at time \(0\) and those of \(T\) at time \(r\), divided by \(\Tr\cT^M\), is the Pfaffian of its two-point functions. Expand this Pfaffian in the set of pairs that join \(S\) to \(T\):
\[
 \frac{\Tr(\cT^{M-r}O\,\cT^rO')}{\Tr\cT^M}=\sum_k\ \sum_{\substack{S'\subset S,\ T'\subset T\\|S'|=|T'|=k}}\pm\det\bigl(c^M_{\psi\psi'}(r)\bigr)_{S',T'}\,\Pf(S\setminus S')\,\Pf(T\setminus T').
\]
Up to unimodular constants the two Pfaffians on the right are values of the state \(\omega_M\) on products of distinct Majorana operators. These products are unitary, so the Pfaffians are at most one in modulus. As \(|S|\) is odd, only odd \(k\) contribute. The sum over \(S',T'\) of \(|\det|\) is at most the sum over sets of \(k\) disjoint pairs of the products of the \(|c^M_{\psi\psi'}(r)|\), hence at most \(\frac1{k!}\bigl(\sum_{\psi,\psi'}|c^M_{\psi\psi'}(r)|\bigr)^k\). Sum over odd \(k\).
\end{proof}

\subsection{The two-point functions}

Order the Majorana operators as \(\xi_1,\eta_1,\xi_2,\eta_2,\dots\) and write \(\psi(v)=\sum_kv_k\psi_k\) for \(v\in\C^{2n}\). Define matrices \(\GU,\GV\) by \(U\psi(v)U^{-1}=\psi(\GU v)\) and \(V\psi(v)V^{-1}=\psi(\GV v)\). A direct computation shows that \(\GV\) has the entry \(1\) at \(\xi_1\) and at \(\eta_n\) and is otherwise block diagonal on the pairs \((\eta_x,\xi_{x+1})\), and that \(\GU^{-1}\) is block diagonal on the pairs \((\xi_x,\eta_x)\), with blocks
\begin{equation}\label{eq:blocks}
 \begin{pmatrix}\cosh2\kappa_x&i\sinh2\kappa_x\\-i\sinh2\kappa_x&\cosh2\kappa_x\end{pmatrix}
 \quad\text{and}\quad
 \begin{pmatrix}\coth2b_x&-i/\sinh2b_x\\i/\sinh2b_x&\coth2b_x\end{pmatrix}
\end{equation}
respectively. The matrix \(\GV^{1/2}\) has \(\kappa_x/2\) in place of \(\kappa_x\). For \(|z|=1\) let
\[
 K(z)=\GU^{-1}-z^{-1}\GV ,
\]
a tridiagonal matrix.

\begin{lemma}\label{le:fourier}
Let \(M\) be even and \(0\le r<M\), and if \(r=0\) let \(\psi\ne\psi'\). Then
\[
 c^M_{\psi\psi'}(r)=\frac2M\sum_{z^M=-1}z^{r-1}\bigl(\GV^{1/2}K(z)^{-1}\GV^{1/2}\bigr)_{\psi\psi'} .
\]
\end{lemma}
\begin{proof}
Let \(\tau=\GV^{1/2}\GU\GV^{1/2}\), so that \(\cT\psi(v)\cT^{-1}=\psi(\tau v)\). This matrix is Hermitian. From \(\cT^M\psi(w)=\psi(\tau^Mw)\cT^M\), the relation \(\psi(u)\psi(w)+\psi(w)\psi(u)=2(u,w)\) with \((u,w)=\sum_ku_kw_k\), and cyclicity of the trace,
\[
 \omega_M\bigl(\psi(u)\psi((1+\tau^M)w)\bigr)=2(u,w).
\]
Since \(M\) is even, \(1+\tau^M\) is invertible, and the matrix \((c^M_{\psi\psi'}(r))\) equals \(2(1+\tau^M)^{-1}\tau^r\). If \(z^M=-1\) then \((1-z^{-1}\tau)\sum_{k<M}z^{-k}\tau^k=1+\tau^M\), so
\[
 (1+\tau^M)^{-1}\tau^r=\frac1M\sum_{z^M=-1}z^r(1-z^{-1}\tau)^{-1}.
\]
Here \(1-z^{-1}\tau\) is invertible because \(\tau\) is Hermitian and \(z\) is not real. Next \(\tau=\GV^{1/2}(\GU\GV)\GV^{-1/2}\) and
\[
 (1-z^{-1}\GU\GV)^{-1}=K(z)^{-1}\GU^{-1}=K(z)^{-1}\bigl(K(z)+z^{-1}\GV\bigr)=1+z^{-1}K(z)^{-1}\GV ,
\]
so \((1-z^{-1}\tau)^{-1}=1+z^{-1}\GV^{1/2}K(z)^{-1}\GV^{1/2}\). The identity contributes \(\frac1M\sum_zz^r\), which vanishes for \(0<r<M\), and for \(r=0\) it contributes to the diagonal only.
\end{proof}

Let \(z=e^{ip}\) with \(p\in(0,\pi)\) and define the vectors
\begin{equation}\label{eq:lr}
\begin{gathered}
 \ell_x=E_{b_x}D_{a_{x-1}}E_{b_{x-1}}\cdots D_{a_1}E_{b_1}e_1,\qquad r_x=E_{b_x}D_{a_x}E_{b_{x+1}}\cdots D_{a_{n-1}}E_{b_n}e_1,\\
 g=\ang{e_1,E_{b_1}D_{a_1}\cdots D_{a_{n-1}}E_{b_n}e_1}.
\end{gathered}
\end{equation}
By Lemma~\ref{le:zeros}, \(g>0\) on \([0,\pi]\).

\begin{lemma}\label{le:green}
Let \(p\in(0,\pi)\) and \(z=e^{ip}\). Let \(\psi\) belong to column \(i\) and \(\psi'\) to column \(j\) with \(i\le j\), and if \(i=j\) let \(\psi\) not come after \(\psi'\) in the order above. Then \(K(z)\) is invertible and
\[
 |K(z)^{-1}_{\psi\psi'}|=|K(z)^{-1}_{\psi'\psi}|=\frac{|\tilde\ell_i|\,|\tilde r_j|}{2g},
\]
where \(\tilde\ell_i=\ell_i\) if \(\psi=\eta_i\) and \(\tilde\ell_i=E_{b_i}^{-1}\ell_i\) if \(\psi=\xi_i\), while \(\tilde r_j=r_j\) if \(\psi'=\xi_j\) and \(\tilde r_j=E_{b_j}^{-1}r_j\) if \(\psi'=\eta_j\). Moreover \(\det K(z)=-2z^{-1}q_ng\), where \(z^{n-1}q_n\) is real, nonzero and independent of \(p\). This last formula also holds at \(p=0\) and \(p=\pi\).
\end{lemma}

This is the usual formula for the inverse of a tridiagonal matrix, once the leading minors are recognized as components of \(\ell_x\). The computation is in Appendix~\ref{app:green}. For \(p\in(-\pi,0)\) the moduli are those at \(-p\), by complex conjugation.

For \(i\le j\) in \(I\) let
\[
 \cK^I_{ij}=\cK^I_{ji}=\sup_{p\in(0,\pi)}\max\frac{|\tilde\ell_i|\,|\tilde r_j|}{2g},
\]
the maximum being over the two choices for each of \(\tilde\ell_i\) and \(\tilde r_j\). The nonzero entries of \(\GV^{1/2}\) in the row of an operator of column \(i\) belong to columns \(i-1,i,i+1\), and their moduli add up to at most \(e^{\kappa_{i-1}+\kappa_i}\), with \(\kappa_0=\kappa_n=0\). Larger values of \(\kappa_0\) and \(\kappa_n\) only weaken this bound. So for \(\psi\) in column \(i\) and \(\psi'\) in column \(j\), Lemmas~\ref{le:fourier} and \ref{le:green} give, uniformly in \(M\) and \(r\),
\begin{equation}\label{eq:cbound}
 |c^M_{\psi\psi'}(r)|\le2e^{\kappa_{i-1}+\kappa_i+\kappa_{j-1}+\kappa_j}\max\{\cK^I_{i'j'}:i',j'\in I,\ |i'-i|\le1,\ |j'-j|\le1\},
\end{equation}
where \(r=0\) with \(\psi=\psi'\) is excluded.

\section{Decay across the columns}\label{sec:across}

Throughout this section \((b_x,\kappa_x)_{x\in\Z}\) satisfies the hypotheses of Theorem~\ref{th:decay}, with \(\kappa_x>0\). For a finite interval \(I\ni x\) let \(\ell^I_x\) and \(r^I_x\) be the vectors \eqref{eq:lr} built from the columns of \(I\). For \(v\ne0\) write \(\hat v=v/|v|\).

\begin{lemma}[Directions]\label{le:dir}
There is a stationary family of random variables \(\chi_x\in(0,1]\), \(x\in\Z\), such that for every finite interval \(I\ni x\) and every \(p\in(0,\pi)\)
\[
 \hat\ell^I_x\ge\chi_xe_1\quad\text{and}\quad\hat r^I_x\ge\chi_xe_1
\]
in the basis \(f\), and such that almost surely \(\log\chi_x=o(|x|)\) as \(|x|\to\infty\).
\end{lemma}
\begin{proof}
We treat \(\ell\) first. Let \(T_x\) be the ratio of the first to the second component of \(\ell^I_x\) in the basis \(f\), and let \(t=\tan(p/2)\). At the left end \(x_0\) of \(I\) we have \(T_{x_0}=e^{4b_{x_0}}t\). For \(x>x_0\), \eqref{eq:basis} gives
\begin{equation}\label{eq:rec}
 T_x=e^{4b_x}\,\frac{\alpha T_{x-1}+\gamma}{\gamma T_{x-1}+\delta}\qquad\text{with }a=a_{x-1}.
\end{equation}
Since \(\alpha\delta>\gamma^2\), the quotient increases in \(T_{x-1}\) from \(\gamma/\delta\) to \(\alpha/\gamma\). As \(\alpha,\delta\le e^{2a}\), both \(\gamma/\delta\) and \(\gamma/\alpha\) are at least \(sc(1-e^{-4a})\). By \eqref{eq:dual}, \(1-e^{-4a_{x-1}}=1-\tanh^2\kappa_{x-1}=\cosh^{-2}\kappa_{x-1}\). With \(\vartheta_x=e^{-4|b_x|}\cosh^{-2}\kappa_{x-1}\) we obtain
\begin{equation}\label{eq:crude}
 sc\,\vartheta_x\le T_x\le(sc\,\vartheta_x)^{-1}\qquad(x>x_0).
\end{equation}

This bound degenerates as \(p\to0\) or \(p\to\pi\). There we use the hypothesis on the means. For \(t_0\in(0,1)\) let \(y_x=e^{-4a_x}+t_0^2\). By monotone convergence \(\E\log y_0\downarrow-4\E a_0\) as \(t_0\downarrow0\). Since \(|\E b_0|<\E a_0\), we can fix \(t_0\) with
\begin{equation}\label{eq:drift}
 \E[4b_0+\log y_0]<0\quad\text{and}\quad\E[-4b_0+\log y_0]<0 .
\end{equation}
Let \(t\le t_0\). As \(\delta\ge c^2e^{2a}\), we have \(\alpha/\delta\le e^{-4a}+t^2\le y\) and \(\gamma/\delta\le t\), so \(T_x\le e^{4b_x}(y_{x-1}T_{x-1}+t)\). By induction \(T_x\le t\,\Pi_x\) with
\[
 \Pi_x=\sum_{l\le x}\exp\Bigl(4b_x+\sum_{k=l}^{x-1}(4b_k+\log y_k)\Bigr),
\]
a sum over all integers \(l\le x\), which does not depend on \(I\). It converges almost surely by \eqref{eq:drift} and the law of large numbers, since \(\log y_k\) is bounded. If instead \(1/t\le t_0\), exchanging \(s\) with \(c\), \(b\) with \(-b\) and \(f_1\) with \(f_2\) turns \(T\) into \(1/T\) and gives \(1/T_x\le t^{-1}\Pi^-_x\), where \(\Pi^-_x\) has \(-b\) in place of \(b\).

We claim that the first inequality of the lemma holds with
\[
 \chi_x=\frac{t_0^2}4\,\frac{\vartheta_x}{1+\Pi_x+\Pi^-_x}.
\]
The components of \(\hat\ell_x\) are \(T_x/\sqrt{1+T_x^2}\) and \(1/\sqrt{1+T_x^2}\), and \(e_1=(s,c)\). Let \(x>x_0\). If \(t\le t_0\), the second component is at least \((1+T_x)^{-1}\ge(1+\Pi_x)^{-1}c\). The first is at least \(\min(T_x,1)/\sqrt2\ge sc\,\vartheta_x/\sqrt2\ge s\vartheta_x/2\), because \(c\ge1/\sqrt2\). The case \(1/t\le t_0\) is symmetric. Otherwise \(s\) and \(c\) are at least \(t_0/\sqrt2\), and by \eqref{eq:crude} both components are at least \(sc\,\vartheta_x/\sqrt2\ge t_0^2\vartheta_x/4\). If \(x=x_0\), then \(\hat\ell_x\ge e^{-4|b_x|}(s,c)\).

It remains to bound the growth of \(\chi_x^{-1}\). As \(\E(|b_0|+\kappa_0)<\infty\), almost surely \(|b_x|+\kappa_{x-1}=o(|x|)\), so \(\log\vartheta_x=o(|x|)\). Let \(-\mu<0\) be the first mean in \eqref{eq:drift}. By the law of large numbers, for every \(\varepsilon>0\) there is a finite random \(C\) with
\[
 \Bigl|\sum_{k=l}^{x-1}(4b_k+\log y_k)+\mu(x-l)\Bigr|\le\varepsilon(|x|+|l|)+C\qquad\text{for all }l\le x .
\]
Since \(|l|\le|x|+(x-l)\), the term \(l\) of \(\Pi_x\) is at most \(\exp(-(\mu-\varepsilon)(x-l)+2\varepsilon|x|+C+4|b_x|)\). Summing over \(l\) and letting \(\varepsilon\downarrow0\) gives \(\log(1+\Pi_x)=o(|x|)\). The same holds for \(\Pi^-_x\).

For \(r\) the recursion is \(r_x=E_{b_x}D_{a_x}r_{x+1}\). All estimates hold with \(a_x\) in place of \(a_{x-1}\) and sums to the right. The series becomes \(\sum_{l\ge x}e^{4b_l}\prod_{x\le k<l}y_ke^{4b_k}\), which has the same independent factors and one extra factor \(e^{4b_l}\) at its far end. As \(b_l=o(|l|)\), it converges and obeys the same growth bound. Take the smaller of the two values of \(\chi_x\).
\end{proof}

For \(i<j\) let
\[
 A_{ij}=\sum_{i\le l<j}a_l,\qquad B_{ij}=\sum_{i<l<j}b_l,
\]
and put \(A_{ii}=0\), \(B_{ii}=-b_i\).

\begin{lemma}\label{le:kernel}
For every finite interval \(I\) and all \(i\le j\) in \(I\),
\[
 \cK^I_{ij}\le\frac{e^{2|b_i|+2|b_j|}}{\chi_i\chi_j}\,e^{-2(A_{ij}-|B_{ij}|)} .
\]
\end{lemma}
\begin{proof}
Let \(W=D_{a_i}E_{b_{i+1}}\cdots E_{b_{j-1}}D_{a_{j-1}}\) if \(i<j\), and \(W=E_{b_i}^{-1}\) if \(i=j\). By \eqref{eq:lr} and the symmetry of the factors, \(g=\ang{\ell_i,Wr_j}\). In the basis \(f\) the entries of \(W\) are nonnegative, so Lemmas~\ref{le:dir} and \ref{le:zeros} give
\[
 g\ge|\ell_i|\,|r_j|\,\chi_i\chi_j\ang{e_1,We_1}\ge|\ell_i|\,|r_j|\,\chi_i\chi_j\,e^{2(A_{ij}-|B_{ij}|)} .
\]
Finally \(|E_b^{-1}v|\le e^{2|b|}|v|\). The factor \(\frac12\) in the definition of \(\cK^I_{ij}\) is not needed, and we drop it.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:decay}(i)]
For \(i\le j\) let
\[
 \Xi_{i,j}=\sum_{k\le i}\ \sum_{l\ge j}8e^{\kappa_{k-1}+\kappa_k+\kappa_{l-1}+\kappa_l}\max_{\substack{|k'-k|\le1\\|l'-l|\le1}}\frac{e^{2|b_{k'}|+2|b_{l'}|}}{\chi_{k'}\chi_{l'}}\,e^{-2(A_{k'l'}-|B_{k'l'}|)},
\]
where \(k'\) and \(l'\) are exchanged if \(k'>l'\). If all \(b_x\), \(x\in I\), are nonzero, then Lemma~\ref{le:wick}, \eqref{eq:cbound} and Lemma~\ref{le:kernel} give \(|\ang{\sigma_{i,0}\sigma_{j,r}}_I|\le\sinh\Xi_{i,j}\) for \(r\ge0\). The factor \(8\) contains the four choices of a pair of operators in given columns. Reflection covers \(r<0\).

If some \(b_x\) vanish, consider the bound before Lemma~\ref{le:kernel} is applied, that is, with \(\cK^I_{k'l'}\) in place of its estimate and sums over \(I\). For fixed \(I\) both sides are continuous in \((b_x)_{x\in I}\), because the state of the strip is, and because \(\ell_k,r_l\) and \(g\) are continuous in \((p,b)\) on \([0,\pi]\times\R^I\) with \(g>0\). So this bound holds for all \(b\), and Lemma~\ref{le:kernel} applies.

By the law of large numbers, for all \(\varepsilon>0\) and \(L<\infty\) there is a finite random \(C\) with
\[
 A_{kl}\ge\E[\min(a_0,L)]\,(l-k)-\varepsilon(|k|+|l|)-C,\qquad|B_{kl}|\le|\E b_0|\,(l-k)+\varepsilon(|k|+|l|)+C
\]
for all \(k\le l\). By Lemma~\ref{le:dir} and \(|b_x|+\kappa_x=o(|x|)\) the remaining factors are \(e^{o(|k|+|l|)}\). Hence for every \(m'<2(\E a_0-|\E b_0|)\) and \(\varepsilon>0\) the term \((k,l)\) of \(\Xi_{i,j}\) is at most \(Ce^{-m'(l-k)+\varepsilon(|k|+|l|)}\), with one finite random \(C\) for all \(k\le l\). If \(k\le i\le0\le j\le l\) then \(|k|+|l|=l-k\), and summing gives \(\Xi_{i,j}\le C'e^{-(m'-\varepsilon)(j-i)}\). This is \eqref{eq:two}. The law of \(\Xi_{i,j}\) depends only on \(j-i\), since all ingredients are stationary functions of the couplings. In particular every \(\Xi_{i,j}\) is almost surely finite.
\end{proof}

Part (ii) of Theorem~\ref{th:decay} is a Riemann--Lebesgue argument, given in Appendix~\ref{app:vertical}. It is not used for Theorem~\ref{th:main}. Part (iii) follows from (i) and (ii). By stationarity, for \(u,v\) at horizontal distance \(n\), \(\E\sup_I\ang{\sigma_u\sigma_v}_I^2\le\E\min(1,\sinh^2\Xi_{0,n})\), whatever the vertical distance. By \eqref{eq:two} this tends to zero as \(n\to\infty\). For each of the remaining finitely many \(n\), (ii) and dominated convergence give the limit zero as the vertical distance grows.

\section{The ordered side}\label{sec:ordered}

We prove part (B) of Theorem~\ref{th:main}. From here on all couplings are nonnegative. We use that correlations and the magnetization \(m_x\) are nondecreasing in the couplings and that \(\ang{\sigma_A\sigma_B}\ge\ang{\sigma_A}\ang{\sigma_B}\) \cite{Gr,KS}, which we refer to as the Griffiths inequalities.

The events \(\{m_x=0\text{ for all }x\}\) and \(\{m_x>0\text{ for all }x\}\) are invariant under shifts of the couplings, so each has probability zero or one. It therefore suffices to show that they have positive probability.

\subsection{Reduction to bounded couplings}\label{sec:redB}

If \(b_x=0\), the spin at \((x,y)\) interacts only with \((x\pm1,y)\). Summing it out leaves a coupling \(\kappa'\) between these two sites with \(\tanh\kappa'=\tanh\kappa_{x-1}\tanh\kappa_x\), that is,
\begin{equation}\label{eq:decimate}
 a'=a_{x-1}+a_x .
\end{equation}
So columns with \(b_x=0\) can be removed exactly, and the dual couplings add.

Let \(\E a_0<\E b_0\). Then \(a_x<\infty\) and \(\kappa_x>0\) almost surely. Choose \(0<h<L<\infty\) with \(\E[\min(b_0,L)\1\{b_0\ge h\}]>\E a_0\), and replace \(b_x\) by \(b'_x=\min(b_x,L)\1\{b_x\ge h\}\), which does not increase the magnetization. Let \(\rho=\Prob(b_0\ge h)>0\). On the event \(b_0\ge h\) let \(\dots<x_{-1}<x_0=0<x_1<\dots\) be the columns with \(b_x\ge h\), and remove all others. The result is a layered model with columns \(j\in\Z\) and
\[
 b_j=b'_{x_j},\qquad a_j=\sum_{x_j\le l<x_{j+1}}a_l .
\]
Conditionally on \(b_0\ge h\), these pairs are independent and identically distributed, as functions of the successive blocks of an independent sequence cut at its visits to a set. Their means are \(\E b'_0/\rho\) and \(\E a_0/\rho\), so the strict inequality is preserved. The plus state is a limit of boxes with plus spins outside. Choosing boxes that are bounded by columns \(x_{\pm N}\) shows that the magnetization of column \(x_j\) is the magnetization of column \(j\) in the reduced model. If it is positive for \(j=0\), then \(m_0>0\) in the original model and, for every \(x\),
\[
 m_x\ge\ang{\sigma_{0,0}\sigma_{x,0}}^+m_0\ge m_0\prod_l\tanh\kappa_l>0
\]
by the Griffiths inequalities, the product being over the gaps between \(0\) and \(x\). It is thus enough to prove \(m_0>0\) almost surely under the additional assumption
\begin{equation}\label{eq:assB}
 h\le b_x\le L,\qquad 0<a_x<\infty,\qquad \E a_0<\E b_0 .
\end{equation}

\subsection{The dual model}

The dual edge that crosses \(\{(x,y),(x+1,y)\}\) joins \((x+\frac12,y-\frac12)\) to \((x+\frac12,y+\frac12)\) and carries the coupling \(\kappa_x^*=a_x\). The dual edge that crosses \(\{(x,y),(x,y+1)\}\) joins \((x-\frac12,y+\frac12)\) to \((x+\frac12,y+\frac12)\) and carries \(b_x^*\in[L^*,h^*]\). So the dual model is layered, as in Figure~\ref{fig}(a). Reflect it and give the index \(-x\) to the dual column at \(x+\frac12\). The column with index \(-x\) then has coupling \(a_x\) along it and coupling \(b_x^*\) to the column with the next index. These pairs are independent and identically distributed, \(b_x^*\ne0\), \(\E(a_0+b_0^*)<\infty\), and the dual of \(b_x^*\) is \(b_x\). The condition of Theorem~\ref{th:decay} becomes \(\E a_0<\E b_0\), which we assumed. The dual sites \((k+\frac12,\cdot)\) and \((-l-\frac12,\cdot)\) have column indices \(-k\le0\) and \(l+1\ge0\). So there are \(m>0\) and a finite random \(C\) such that for all \(k,l\ge1\), all rows \(y,y'\) and all finite boxes \(\Lambda^*\) of the dual lattice that contain both sites,
\begin{equation}\label{eq:dualdecay}
 \ang{\sigma_{k+\frac12,y}\,\sigma_{-l-\frac12,y'}}^{\rm free}_{\Lambda^*}\le\sinh\bigl(Ce^{-m(k+l)}\bigr).
\end{equation}
Here the box correlation is at most the one in the strip that contains the box, by the Griffiths inequalities.

\subsection{No large dual circuits}

Let \(\Lambda=[-N,N]^2\cap\Z^2\) with plus spins outside, and let \(\phi\) be the corresponding random-cluster measure with \(q=2\) \cite{FK,Gri}. An edge with coupling \(J\) has the parameter \(1-e^{-2J}\), and all sites outside \(\Lambda\) are identified. Then \(\ang{\sigma_{0,0}}^+_\Lambda=\phi(0\leftrightarrow\text{outside})\). Declare a dual edge open when the edge it crosses is closed. As \((e^{2J}-1)(e^{2J^*}-1)=2\), the open dual edges are distributed as the free random-cluster measure on the box \(\Lambda^*\) of dual sites in \([-N-\frac12,N+\frac12]^2\), with the couplings of the dual model. In that measure two sites are connected with probability equal to their free two-point function in \(\Lambda^*\).

For \(1\le R<N\) let \(S_R=\{(x,0):|x|\le R\}\), and write \(S_R\leftrightarrow\text{outside}\) for the event that some site of \(S_R\) is connected to the outside. Given a configuration \(\omega\), let \(\omega'\) be \(\omega\) with all edges between neighbours in \(S_R\) opened. In \(\omega'\) the segment \(S_R\) lies in one cluster, which reaches the outside exactly when \(S_R\leftrightarrow\text{outside}\) in \(\omega\). If it does not, there is a circuit in \(\Lambda^*\) that surrounds \(S_R\) and consists of dual edges open for \(\omega'\), hence open for \(\omega\). This circuit crosses the row \(y=0\) to the right and to the left of \(S_R\). The dual edges that cross this row are those between \((x+\frac12,-\frac12)\) and \((x+\frac12,\frac12)\). So for some \(k,l\ge R\) the dual sites \((k+\frac12,\frac12)\) and \((-l-\frac12,\frac12)\) both lie on the circuit and are connected, see Figure~\ref{fig}(b). By \eqref{eq:dualdecay},
\begin{equation}\label{eq:peierls}
 \phi(S_R\not\leftrightarrow\text{outside})\le\sum_{k,l\ge R}\sinh\bigl(Ce^{-m(k+l)}\bigr),
\end{equation}
uniformly in \(N\). The right side tends to zero as \(R\to\infty\). Fix a random \(R\) for which it is at most \(\frac12\).

Let \(F\) be the event that all edges between neighbours in \(S_R\) are open. The events \(F\) and \(\{S_R\leftrightarrow\text{outside}\}\) are increasing, and an edge with coupling \(J\) is open with conditional probability at least \((1-e^{-2J})/(1+e^{-2J})=\tanh J\) given all other edges. By the Fortuin--Kasteleyn--Ginibre inequality \cite{FKG}
\[
 \ang{\sigma_{0,0}}^+_\Lambda\ge\phi(F)\,\phi(S_R\leftrightarrow\text{outside})\ge\frac12\prod_{x=-R}^{R-1}\tanh\kappa_x>0
\]
for every \(N>R\). Letting \(N\to\infty\) gives \(m_0>0\), which proves part (B).

\section{The disordered side}\label{sec:disordered}

We prove part (A) of Theorem~\ref{th:main}. If \(m_x=0\) for all \(x\), then every site has the same mean in the plus and in the minus state. By the Fortuin--Kasteleyn--Ginibre inequality these two states then coincide, and the Gibbs state is unique. So it suffices to show that the magnetization vanishes.

\subsection{Reduction to bounded couplings}

If \(\kappa_x=\infty\), the columns \(x\) and \(x+1\) have equal spins. They act as one column with the coupling \(b_x+b_{x+1}\) along it. This operation is dual to \eqref{eq:decimate}.

Let \(\E b_0<\E a_0\le\infty\). For \(0<h<L<\infty\) increase \(b_x\) to \(b_x+h\) and \(\kappa_x\) to \(\max(\kappa_x,h)\), and set \(\kappa_x=\infty\) if \(\kappa_x>L\). This replaces \(a_x\) by \(a'_x=\min(a_x,h^*)\1\{a_x\ge L^*\}\), whose mean tends to \(\E a_0\) as \(h\to0\) and \(L\to\infty\). Fix the constants so that \(\E b_0+h<\E a'_0\) and \(\rho=\Prob(\kappa_0\le L)>0\). On the event \(\kappa_{-1}\le L\), of positive probability, merge the columns that are joined by infinite couplings into blocks, column \(0\) being the first of its block. Conditionally on this event, the pairs formed by the sum of the \(b_x+h\) over a block and the coupling at its right end are independent and identically distributed. The corresponding means are \((\E b_0+h)/\rho<\E a'_0/\rho\).

To compare magnetizations, take finite boxes with plus spins outside whose left and right sides are ends of blocks. In such a box the magnetization does not decrease when the couplings are increased to large finite values. The limit in which some of the finitely many \(\kappa_x\) become infinite exists and is the merged model. Now let the boxes grow. If the magnetization of the merged model vanishes in every column, then \(m_x=0\) for every \(x\). By stationarity it is enough to prove \(m_0=0\) almost surely under the additional assumption
\begin{equation}\label{eq:assA}
 b_x\ge h>0,\qquad\E b_0<\infty,\qquad h\le\kappa_x\le L,\qquad\E b_0<\E a_0 .
\end{equation}

\subsection{A linear bound}

Let \(I=[-n,n]\). By the Griffiths inequalities \(m_0\) is at most the magnetization of the origin in the box \(I\times[-M,M]\) with plus spins outside. This is a free box with nonnegative magnetic fields on its boundary sites. The fields are \(\kappa_n\) on the right side, \(\kappa_{-n-1}\) on the left side and \(b_x\) at the top and bottom of column \(x\), and they add at the corners. Multiply all fields by \(\theta\in[0,1]\). By the Griffiths--Hurst--Sherman inequality \cite{GHS} the magnetization is concave in \(\theta\), and it vanishes at \(\theta=0\). So its value at \(\theta=1\) is at most its derivative at \(\theta=0\), a sum of fields times free two-point functions. These increase when the box is replaced by the strip \(I\times\Z\). Hence for every \(M\)
\begin{equation}\label{eq:linear}
 m_0\le\kappa_n\sum_{|y|\le M}\ang{\sigma_{0,0}\sigma_{n,y}}_I+\kappa_{-n-1}\sum_{|y|\le M}\ang{\sigma_{0,0}\sigma_{-n,y}}_I+2\sum_{x\in I}b_x\ang{\sigma_{0,0}\sigma_{x,M}}_I .
\end{equation}
Theorem~\ref{th:decay}(i) makes every term of the first two sums exponentially small in \(n\). We still need to control how many of them matter.

\subsection{The gap of a strip}

Relabel \(I\) as \(\{1,\dots,\nu\}\) with \(\nu=2n+1\), and use the notation of Section~\ref{sec:strip}. Since \(b_x>0\), the operators \(U\) and \(\cT\) and the matrix \(\tau=\GV^{1/2}\GU\GV^{1/2}\) are positive definite. Let \(G\) be the polynomial of Lemma~\ref{le:zeros} with \(G(\cos p)=g\), where \(g\) is given by \eqref{eq:lr}.

\begin{lemma}\label{le:gap}
There are numbers \(0<\varepsilon_1\le\dots\le\varepsilon_\nu\) such that
\begin{equation}\label{eq:product}
 G(c)=G(1)\prod_{k=1}^{\nu}\frac{\cosh\varepsilon_k-c}{\cosh\varepsilon_k-1},
\end{equation}
and
\[
 0\le\ang{\sigma_{i,0}\sigma_{j,r}}_I\le e^{-\varepsilon_1|r|}\qquad\text{for all }i,j\in I,\ r\in\Z .
\]
\end{lemma}
\begin{proof}
Conjugation by \(\cT\) preserves the anticommutators of the Majorana operators, so \(\tau^T\tau=1\). As \(\tau\) is Hermitian, \(\tau^{-1}=\tau^T=\bar\tau\). If \(\tau v=\mu v\), then \(\bar\tau\bar v=\mu\bar v\), so \(\tau\bar v=\mu^{-1}\bar v\). By Lemma~\ref{le:green} at \(p=0\), \(\det K(1)=-2q_\nu g(0)\ne0\). Since \(K(1)=\GU^{-1}(1-\GU\GV)\) and \(\GU\GV\) is conjugate to \(\tau\), the number \(1\) is not an eigenvalue of \(\tau\). So complex conjugation pairs the eigenvectors, and the eigenvalues of \(\tau\) are \(e^{\pm\varepsilon_k}\) with \(\varepsilon_k>0\), \(1\le k\le\nu\). As \(\det\GU=1\),
\[
 \det K(e^{ip})=\prod_k(1-z^{-1}e^{\varepsilon_k})(1-z^{-1}e^{-\varepsilon_k})=\prod_k2z^{-1}(\cos p-\cosh\varepsilon_k).
\]
By Lemma~\ref{le:green} the left side is a constant times \(z^{-\nu}G(\cos p)\). This gives \eqref{eq:product}.

Let \(\lambda\) and \(\Phi\) be the largest eigenvalue of \(\cT\) and its positive unit eigenvector, as in the proof of Lemma~\ref{le:wick}. If \(\tau v=\mu v\), then \(\cT\psi(v)\Phi=\mu\lambda\,\psi(v)\Phi\), so \(\psi(v)\Phi=0\) when \(\mu>1\). The Majorana operators generate all matrices, so the products of operators \(\psi(v)\), with \(v\) in a basis of eigenvectors of \(\tau\), span the whole space when applied to \(\Phi\). Their anticommutators are scalars. Moving the factors with \(\mu>1\) to the right shows that the products of operators \(\psi(v)\) with eigenvalues \(\mu=e^{-\varepsilon_k}\) already suffice. Such a product with \(q\) factors maps \(\Phi\) to zero or to an eigenvector of \(\cT\) with eigenvalue at most \(\lambda e^{-q\varepsilon_1}\), on which \(P=(-1)^q\). Hence \(\cT\le\lambda e^{-\varepsilon_1}\) on the subspace \(P=-1\). For \(r\ge0\) the two-point function is \(\lambda^{-r}\ang{Z_i\Phi,\cT^rZ_j\Phi}\), and \(Z_i\Phi\) and \(Z_j\Phi\) are unit vectors in this subspace. Nonnegativity is a Griffiths inequality.
\end{proof}

The gap \(\varepsilon_1\) can be small when the strip contains long stretches that are locally ordered. The next lemma shows that it is not exponentially small in the width.

\begin{lemma}\label{le:sub}
Assume \eqref{eq:assA}, and let \(\varepsilon_1(n)\) be the gap of the strip \([-n,n]\times\Z\). Almost surely \(\log(1/\varepsilon_1(n))\le o(n)\).
\end{lemma}
\begin{proof}
The logarithmic derivative of \eqref{eq:product} at \(c=1\) gives the sum rule
\begin{equation}\label{eq:sumrule}
 \frac1{\cosh\varepsilon_1-1}\le\sum_k\frac1{\cosh\varepsilon_k-1}=-\frac{G'(1)}{G(1)} .
\end{equation}
We compute the right side by expanding \(g\) at \(p=0\). The diagonal entries of \(E_b\) are \(\cosh2b\mp\cos p\sinh2b\), and its off-diagonal entries are \(\sin p\sinh2b\). To second order in \(p\), a path from \(e_1\) to \(e_1\) through the product either stays in the first component or leaves it at one column \(i\) and returns at one column \(j>i\). At \(p=0\) a column contributes \(e^{-2b}\) in the first component and \(e^{2b}\) in the second, and a gap contributes \(e^{2a}\) and \(e^{-2a}\). So \(g=G(1)(1+\Sigma p^2+O(p^4))\) with
\begin{equation}\label{eq:S}
 \Sigma=\frac12\sum_ie^{2b_i}\sinh2b_i+\sum_{i<j}e^{2b_i}\sinh2b_i\;e^{2b_j}\sinh2b_j\;\exp\Bigl(4\sum_{i<l<j}b_l-4\sum_{i\le l<j}a_l\Bigr).
\end{equation}
As \(\cos p=1-p^2/2+O(p^4)\), we have \(-G'(1)/G(1)=2\Sigma\).

Return to the labels \(-n\le x\le n\). By the law of large numbers and \(\E b_0<\E a_0\), for every \(\varepsilon>0\) there is a finite random \(C\) with
\[
 b_x\le\varepsilon|x|+C,\qquad\sum_{i<l<j}b_l-\sum_{i\le l<j}a_l\le\varepsilon(|i|+|j|)+C\qquad\text{for all }x\text{ and all }i<j .
\]
So \(\Sigma\le C'(2n+1)^2e^{16\varepsilon n}\) for all \(n\), and since \(\varepsilon\) is arbitrary, \(\log^+\Sigma\le o(n)\). By \eqref{eq:sumrule}, \(\cosh\varepsilon_1-1\ge1/(2\Sigma)\). Because \(\cosh u-1\le u^2\) for \(0\le u\le1\), we get \(\varepsilon_1\ge\min(1,(2\Sigma)^{-1/2})\).
\end{proof}

\subsection{Conclusion}

Let \(M\to\infty\) in \eqref{eq:linear} with \(n\) fixed. By Lemma~\ref{le:gap} the last sum tends to zero. The hypotheses of Theorem~\ref{th:decay} hold by \eqref{eq:assA}. Fix \(0<m<\min(1,2(\E a_0-\E b_0))\). By \eqref{eq:two}, applied to the pairs of columns \((0,n)\) and \((-n,0)\), there is a finite random \(C\) with \(\ang{\sigma_{0,0}\sigma_{\pm n,y}}_I\le Ce^{-mn}\) for all \(y\) and \(n\). Together with Lemma~\ref{le:gap}, for every integer \(R\ge1\),
\[
 \sum_{y\in\Z}\ang{\sigma_{0,0}\sigma_{\pm n,y}}_I\le(2R+1)Ce^{-mn}+\frac{2e^{-\varepsilon_1R}}{1-e^{-\varepsilon_1}} .
\]
Take \(R=\lceil n/\varepsilon_1\rceil\). By Lemma~\ref{le:sub}, \(1/\varepsilon_1\le e^{o(n)}\), so both terms are at most \(e^{-mn+o(n)}\). Since \(\kappa_n,\kappa_{-n-1}\le L\), \eqref{eq:linear} yields \(m_0\le e^{-mn+o(n)}\), and \(n\to\infty\) gives \(m_0=0\). This completes the proof of Theorem~\ref{th:main}. \qed

\section{What remains open}\label{sec:open}

\paragraph{The critical point.} We prove nothing when \(\E a_0=\E b_0\). No choice of \(t_0\) makes the first mean in \eqref{eq:drift} negative there, and the directions of \(\ell\) and \(r\) are no longer controlled uniformly in the momentum. We do not know from our argument whether the magnetization vanishes at \(\beta_c\).

\paragraph{The free energy.} For layered disorder the transition is expected to be of infinite order \cite[Introduction]{MT}. Theorem~\ref{th:main} locates the change in the set of Gibbs states and does not establish any singularity of the free energy, at \(\beta_c\) or elsewhere.

\paragraph{Couplings of both signs.} Theorem~\ref{th:decay} covers the side \(|\E b_0|<\E a_0\). For \(|\E b_0|>\E a_0\) with couplings of both signs, the argument of Section~\ref{sec:ordered} is not available, because the random-cluster comparison and the Griffiths inequalities need ferromagnetic couplings.

\paragraph{Boundary conditions and general disorder.} In Theorem~\ref{th:decay} the strips are infinite along the layers. With couplings of both signs, a boundary at finite distance in that direction is not covered, since momentum is then not conserved and there are no comparison inequalities. Nothing here applies to the Edwards--Anderson model with independent couplings on all bonds, where neither coordinate has any translation invariance.

\appendix

\section{The inverse of the tridiagonal matrix}\label{app:green}

We prove Lemma~\ref{le:green}. By \eqref{eq:blocks}, with \(\kappa_0=\kappa_n=0\), the diagonal entries of \(K(z)\) are \(\coth2b_x-z^{-1}\cosh2\kappa_{x-1}\) at \(\xi_x\) and \(\coth2b_x-z^{-1}\cosh2\kappa_x\) at \(\eta_x\). The products of opposite off-diagonal entries are \(1/\sinh^22b_x\) for \((\xi_x,\eta_x)\) and \(z^{-2}\sinh^22\kappa_x\) for \((\eta_x,\xi_{x+1})\), and the two entries of each pair have the same modulus.

\paragraph{Leading minors.}
Let \(\Theta_\psi\) be the leading principal minor of \(K(z)\) that ends at \(\psi\), and let \(\hat\Theta_x\) be the one that ends at \(\eta_x\) with \(\kappa_x\) replaced by zero. The empty minor is \(1\). Write \(\ell_x=(\ell^1_x,\ell^2_x)\) in the \emph{standard} basis, with real components. We claim that
\begin{equation}\label{eq:minors}
\begin{gathered}
 \Theta_{\xi_x}=q_x(\ell^1_x+i\ell^2_x),\qquad\hat\Theta_x=-2z^{-1}q_x\ell^1_x,\\
 q_1=\frac1{\sinh2b_1},\qquad q_{x+1}=-q_xz^{-1}\frac{\sinh2\kappa_x}{\sinh2b_{x+1}} .
\end{gathered}
\end{equation}
For \(x=1\) we have \(\ell_1=(\cosh2b_1-\cos p\sinh2b_1,\ \sin p\sinh2b_1)\). Then \(\Theta_{\xi_1}=\coth2b_1-z^{-1}=q_1(\ell^1_1+i\ell^2_1)\) and
\[
 \hat\Theta_1=(\coth2b_1-z^{-1})^2-\frac1{\sinh^22b_1}=1-2z^{-1}\coth2b_1+z^{-2}=-2z^{-1}q_1\ell^1_1 .
\]
Suppose \eqref{eq:minors} holds for \(x\). Write \(C=\cosh2\kappa_x\), \(S=\sinh2\kappa_x\), \(b=b_{x+1}\) and \(\zeta=\zeta^1+i\zeta^2\), where \((\zeta^1,\zeta^2)=D_{a_x}\ell_x\). From \(e^{2a_x}=\coth\kappa_x\) we get \(C+1=Se^{2a_x}\) and \(C-1=Se^{-2a_x}\). Restoring \(\kappa_x\) changes the diagonal entry at \(\eta_x\) only, so
\[
 \Theta_{\eta_x}=\hat\Theta_x+z^{-1}(1-C)\Theta_{\xi_x}=-q_xz^{-1}\bigl[(C+1)\ell^1_x+(C-1)i\ell^2_x\bigr]=-q_xz^{-1}S\,\zeta=q_{x+1}\sinh2b\;\zeta .
\]
The three-term recursion for the minors gives
\begin{align*}
 \Theta_{\xi_{x+1}}&=(\coth2b-z^{-1}C)\Theta_{\eta_x}-z^{-2}S^2\Theta_{\xi_x}\\
 &=-q_xz^{-1}S\bigl(\coth2b\;\zeta-z^{-1}\bar\zeta\bigr)=q_{x+1}\bigl(\cosh2b\;\zeta-z^{-1}\sinh2b\;\bar\zeta\bigr).
\end{align*}
Since \(\ell_{x+1}=E_bD_{a_x}\ell_x\), the last bracket is \(\ell^1_{x+1}+i\ell^2_{x+1}\). For the second claim,
\begin{align*}
 \frac{\hat\Theta_{x+1}}{q_{x+1}}&=(\coth2b-z^{-1})(\ell^1_{x+1}+i\ell^2_{x+1})-\frac{\zeta}{\sinh2b}\\
 &=\zeta\bigl(\sinh2b-z^{-1}\cosh2b\bigr)-z^{-1}\bar\zeta\bigl(\cosh2b-z^{-1}\sinh2b\bigr)\\
 &=-z^{-1}\bigl[(\cosh2b\;\zeta-z^{-1}\sinh2b\;\bar\zeta)+(\cosh2b\;\bar\zeta-z\sinh2b\;\zeta)\bigr]=-2z^{-1}\ell^1_{x+1},
\end{align*}
because the two terms in the last bracket are complex conjugates. This proves \eqref{eq:minors}.

For \(x=n\) it gives \(\det K(z)=\hat\Theta_n=-2z^{-1}q_ng\), and by \eqref{eq:minors} \(z^{n-1}q_n\) is real, nonzero and independent of \(p\). Both sides are continuous in \(p\), so the formula extends to \(p=0\) and \(p=\pi\). As \(g>0\), \(K(z)\) is invertible.

\paragraph{The inverse.}
Taking moduli, \(|\Theta_{\xi_x}|=|q_x||\ell_x|\), and the minor that ends just before \(\xi_x\) has modulus \(|q_x\sinh2b_x||E_{b_x}^{-1}\ell_x|\). For \(x>1\) this is the formula for \(\Theta_{\eta_{x-1}}\), and for \(x=1\) both sides are \(1\). By reflection, let
\[
 q'_x=\prod_{x\le l<n}\sinh2\kappa_l\Big/\prod_{x\le l\le n}|\sinh2b_l| .
\]
Then the trailing minor that starts at \(\eta_x\) has modulus \(q'_x|r_x|\), and the one that starts just after \(\eta_x\) has modulus \(q'_x|\sinh2b_x||E_{b_x}^{-1}r_x|\).

For a tridiagonal matrix and \(\psi\) not after \(\psi'\), the modulus of both \(K^{-1}_{\psi\psi'}\) and \(K^{-1}_{\psi'\psi}\) is the leading minor that ends before \(\psi\), times the off-diagonal entries between \(\psi\) and \(\psi'\), times the trailing minor that starts after \(\psi'\), divided by \(\det K\), all in modulus. For \(\psi=\eta_i\) and \(\psi'=\xi_j\) with \(i<j\) the numerator is
\[
 |q_i||\ell_i|\cdot\prod_{i\le l<j}\sinh2\kappa_l\prod_{i<l<j}\frac1{|\sinh2b_l|}\cdot q'_j|r_j|=|q_n||\ell_i||r_j|,
\]
since \(|q_i|=\prod_{l<i}\sinh2\kappa_l/\prod_{l\le i}|\sinh2b_l|\). Replacing \(\eta_i\) by \(\xi_i\) replaces \(|q_i||\ell_i|\) by \(|q_i\sinh2b_i||E_{b_i}^{-1}\ell_i|\) and adds one off-diagonal entry \(1/|\sinh2b_i|\). Replacing \(\xi_j\) by \(\eta_j\) is the same on the other side. The case \(i=j\) is the same count. Division by \(|\det K|=2|q_n|g\) gives the lemma. \qed

\section{Decay along the columns}\label{app:vertical}

We prove Theorem~\ref{th:decay}(ii). By reflection let \(r>0\).

\paragraph{The limit \(M\to\infty\).}
By Lemma~\ref{le:green}, \(K(z)^{-1}\) is continuous on the unit circle when all \(b_x\ne0\). So as \(M\to\infty\) the sum in Lemma~\ref{le:fourier} converges to
\[
 c^I_{\psi\psi'}(r)=\frac1\pi\int_{-\pi}^{\pi}e^{ip(r-1)}F^I(p)\,dp,\qquad F^I=\bigl(\GV^{1/2}K(e^{ip})^{-1}\GV^{1/2}\bigr)_{\psi\psi'},
\]
and Lemma~\ref{le:wick} gives \(|\ang{\sigma_{i,0}\sigma_{j,r}}_I|\le\sinh\sum_{\psi\in S,\psi'\in T}|c^I_{\psi\psi'}(r)|\). We also need \(F^I\) with its phase. In the proof of Lemma~\ref{le:green} the factors \(\sinh2b_l\) and \(\sinh2\kappa_l\) cancel together with their signs. The powers of \(-z^{-1}\) are \(i-1\) from \(q_i\), \(n-j\) from the trailing minor, \(j-i\) from the off-diagonal entries and \(n\) from the determinant. So for \(p\in(0,\pi)\), and for \(\psi\) in column \(i\) not after \(\psi'\) in column \(j\),
\begin{equation}\label{eq:phase}
 K(z)^{-1}_{\psi\psi'}=-z\,\theta\,\frac{(\tilde\ell^1_i+i\tilde\ell^2_i)(\tilde r^1_j+i\tilde r^2_j)}{2g}
\end{equation}
with standard components on the right and a constant \(\theta\in\{1,i,-i\}\) that depends only on the types of \(\psi\) and \(\psi'\). The transposed entry has \(\bar\theta\) in place of \(\theta\). The power of \(z\) does not grow with \(I\). The right side of \eqref{eq:phase} is continuous in \((p,b)\) on \([0,\pi]\times\R^I\). If some \(b_x\) vanish, we define \(F^I\) and \(c^I\) by it. So the bound by \(\sinh\sum|c^I|\) extends to couplings \(b\) with zeros.

\paragraph{Reduction to a Lipschitz bound.}
Fix \(i\le j\). For \(\psi\in S\) and \(\psi'\in T\) the numbers \(\sup_I|c^I_{\psi\psi'}(r)|\) are bounded, uniformly in \(r\), by the terms of the convergent series \(\Xi_{i,j}\). So it is enough to show that \(\sup_I|c^I_{\psi\psi'}(r)|\to0\) as \(r\to\infty\) for fixed \(\psi,\psi'\), now in columns that we again call \(i\) and \(j\). By \eqref{eq:cbound} and Lemma~\ref{le:kernel}, \(|F^I|\le C\) with \(C\) random and independent of \(I\). Let \(0<\varrho<\pi/4\). The set of \(p\) within \(\varrho\) of \(0\) or \(\pm\pi\) contributes at most a constant times \(C\varrho\). We claim that on \([\varrho,\pi-\varrho]\) the function \(F^I\) is Lipschitz with a random constant that does not depend on \(I\). The same then holds on \([-\pi+\varrho,-\varrho]\) by complex conjugation. Integration by parts bounds the contribution of these intervals by \(C(\varrho)/r\). Letting \(r\to\infty\) and then \(\varrho\to0\) proves (ii).

\paragraph{The Lipschitz bound.}
Write \(g=\ang{\ell_{i'},Wr_{j'}}\) as in the proof of Lemma~\ref{le:kernel}, where \(i'\) and \(j'\) are the columns that enter \(F^I\), at distance at most one from \(i\) and \(j\). By \eqref{eq:phase} each entry of \(K^{-1}\) that enters \(F^I\) is \(z\) times a function of \(p\), \(\ell_{i'}\) and \(r_{j'}\) that is homogeneous of degree zero in each vector. It is therefore a smooth function of \(p\), of the ratio \(T_{i'}\) from the proof of Lemma~\ref{le:dir} and of the corresponding ratio for \(r_{j'}\), with fixed local parameters. The way \(F^I\) depends on whether \(i\pm1\) and \(j\pm1\) belong to \(I\) gives finitely many cases. By \eqref{eq:crude}, and directly at the ends of \(I\), the ratios stay in a compact subset of \((0,\infty)\) that depends only on \(\varrho\) and the local parameters. On this set \(g/(|\ell_{i'}||r_{j'}|)\) is bounded below. So it suffices that \(\log T^I_x(p)\), for fixed \(x\), is Lipschitz on \([\varrho,\pi-\varrho]\) uniformly in \(I\), and likewise for \(r\).

In \eqref{eq:rec} regard \(\log T_x\) as a function of \(\log T_{x-1}\) and \(p\). With \(T=T_{x-1}\), its derivative in \(\log T\) is
\[
 \frac{T}{(\alpha T+\gamma)(\gamma T+\delta)}=\frac1{\alpha\delta+\gamma^2+\alpha\gamma T+\gamma\delta/T}\le\bigl(\sqrt{1+\gamma^2}+\gamma\bigr)^{-2}=e^{-2\arcsinh\gamma}\le e^{-4a_{x-1}\sin p} .
\]
The first inequality uses \(\alpha\gamma T+\gamma\delta/T\ge2\gamma\sqrt{\alpha\delta}\) and \(\alpha\delta=1+\gamma^2\). The last one holds because \(\gamma=\sin p\sinh2a\) and \(\arcsinh\) is concave on \([0,\infty)\). Let a dot denote \(d/dp\) at fixed \(a\). Then \(\dot\alpha=\gamma\), \(\dot\delta=-\gamma\) and \(\dot\gamma=\cos p\sinh2a\), and the derivative of \(\log T_x\) in \(p\) at fixed \(T\) is
\[
 \frac{\gamma T+\dot\gamma}{\alpha T+\gamma}-\frac{\dot\gamma T-\gamma}{\gamma T+\delta} .
\]
Since \(\gamma/\alpha\le\cot(p/2)\), \(\gamma/\delta\le\tan(p/2)\) and \(|\dot\gamma|/\gamma=|\cot p|\), it is bounded by a constant \(C_\varrho\), uniformly in \(a\) and \(T\). At the left end \(x_0\) of \(I\) the derivative of \(\log T_{x_0}=4b_{x_0}+\log\tan(p/2)\) is \(1/\sin p\). Iterating the recursion,
\[
 \Bigl|\frac{d}{dp}\log T^I_x\Bigr|\le C'_\varrho\sum_{l\le x}\exp\Bigl(-4\sin\varrho\sum_{l\le k<x}a_k\Bigr).
\]
The right side does not depend on \(I\) and is almost surely finite, as \(\E a_0>0\). The argument for \(r\) is the same with sums to the right. \qed

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, run numerical checks of the identities, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}